\documentclass[10pt]{article}
\usepackage[left=1in,right=1in,top=0.78in,bottom=0.78in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp transient amplification threshold for conformal Bjorken shear},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\title{Sharp transient amplification threshold for conformal Bjorken shear}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\quad \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For the neutral transverse sector of the first-order conformal viscous Bjorken equations, we determine exactly when a nonzero Fourier mode of longitudinal vorticity exceeds its initial amplitude. The mixed Landau-frame stress supplies a time-dependent inertia. The exact solution reduces the threshold to a single running weighted average whose maximum is characterized analytically. In particular, initial damping can coexist with later amplification; a rational example certifies the distinction. This result concerns the specified first-order constitutive model, not the validity of its gradient expansion.
\end{abstract}
\section{Model and question}
Long-wavelength vorticity amplification in Bjorken flow is known \cite{FW}. The full linearized viscous equations were derived in \cite{FM}. We specialize the neutral transverse equation of \cite[Eq.~(51)]{FM}, retaining viscous inertia and the exact conformal viscous temperature background. Our question is the sharp all-time amplitude criterion, including the distinction from initial growth. We work only in the stated first-order model.

Use Milne coordinates $(\tau,x,y,\eta_s)$ with metric $\operatorname{diag}(1,-1,-1,-\tau^2)$ and stress
\[
 T^{\mu\nu}=wu^\mu u^\nu-pg^{\mu\nu}+2\eta\sigma^{\mu\nu},\quad
 \sigma^{\mu\nu}=\Delta^{\mu\alpha}\Delta^{\nu\beta}\nabla_{(\alpha}u_{\beta)}-\tfrac13\Delta^{\mu\nu}\theta ,
\]
where $\Delta^{\mu\nu}=g^{\mu\nu}-u^\mu u^\nu$, $\theta=\nabla_\mu u^\mu$, $u^2=1$. The equation of state is $\varepsilon=cT^4$, $p=\varepsilon/3$, $w=\varepsilon+p=4cT^4/3$, $c>0$, and $\eta=Hw/T$ for fixed $H>0$; bulk viscosity vanishes. The Bjorken background $u=(1,0,0,0)$ satisfies
\begin{equation}\label{temp}
 T'+T/(3\tau)=4H/(9\tau^2),\qquad
 T=C\tau^{-1/3}-2H/(3\tau),\quad
 C=(T_0+2H/(3\tau_0))\tau_0^{1/3}.
\end{equation}
Here $T_0,\tau_0>0$, so $T>0$ for all $\tau\ge\tau_0$. This follows from $\tau^{-1/3}\ge\tau_0^{2/3}/\tau$.

Fix real $k\ne0$ and consider the transverse perturbation
$\delta u^y=v(\tau)e^{ikx}$ with no other velocity perturbations and $\delta T=0$ (real part understood). It is independent of $y,\eta_s$. The longitudinal spatial vorticity amplitude is $ikv/2$ in the convention $\boldsymbol\omega=\nabla\times\mathbf u/2$. We ask when $|v(\tau)|>|v(\tau_0)|$ at some later time for a nonzero initial mode.
\section{Exact transverse equation}
The background has $\pi^{xx}=\pi^{yy}=2\eta/(3\tau)$, $\pi^{\mu\nu}=2\eta\sigma^{\mu\nu}$. Differentiating $u_\mu\pi^{\mu y}=0$ gives $\delta\pi^{\tau y}=2\eta v e^{ikx}/(3\tau)$. Direct spatial projection gives $\delta\sigma^{xy}=-ikv e^{ikx}/2$; the perturbed divergence vanishes. Thus the only independent stress perturbations are the two mixed components
\[
 \delta T^{\tau y}=A v e^{ikx},\quad
 \delta T^{xy}=-ik\eta v e^{ikx},\qquad
 A=w+2\eta/(3\tau)>0.
\]
The $y$ conservation equation is $\partial_\tau(\tau\delta T^{\tau y})+\partial_x(\tau\delta T^{xy})=0$ since $\sqrt{|g|}=\tau$ and the Milne connection has no upper $y$ index. All other components of the linearized conservation equations vanish in this sector. Hence
\begin{equation}\label{modal}
 (\tau A v)'=-\tau\eta k^2v .
\end{equation}
For comparison, Eq.~(51) of \cite{FM} in this neutral sector is $A v'+[p'+2\eta'/(3\tau)+4\eta/(3\tau^2)+\eta k^2]v=0$. Energy conservation $\varepsilon'=-w/\tau+4\eta/(3\tau^2)$ makes the square-bracket term equal to $A'+A/\tau+\eta k^2$. Thus \eqref{modal} is not a new hydrodynamic operator.

Put $z=H/(\tau T)$. From \eqref{temp},
\[
 z'=-\frac{z}{\tau}(2/3+4z/9),\qquad
 (\log(\tau A))'=\frac{4z-1}{3\tau}.
\]
For the latter, $A=w(1+2z/3)$ and the derivative of $\log(1+2z/3)$ equals $-4z/(9\tau)$. Define
\[
 q=\frac{1-4z}{3\tau},\quad d=\frac{\eta}{A}
 =\frac{\tau z}{1+2z/3}=\frac{H}{C}\tau^{1/3},\quad
 g=\frac{q}{d}.
\]
Equation \eqref{modal} becomes $v'=(q-k^2d)v$. In particular the sign of $q-k^2d$ is not the sign of a viscosity-only damping term.
\section{The exact global threshold}
For $\tau>\tau_0$, let
\begin{align}
 W(\tau)&=\int_{\tau_0}^\tau d(s)\,ds =\frac{3H}{4C}(\tau^{4/3}-\tau_0^{4/3}),\\
 I(\tau)&=\int_{\tau_0}^\tau q(s)\,ds=\log\frac{\tau_0A(\tau_0)}{\tau A(\tau)},\qquad
 R(\tau)=I(\tau)/W(\tau).
\end{align}
An explicit expression for the remaining background factor is
\[
 \tau A=\frac{4c}{3}C^4\tau^{-1/3}
 \left(1-\frac{2H}{3C\tau^{2/3}}\right)^3.
\]
The amplitude ratio is $\exp(W(R-k^2))$ exactly. Define $z_*=(\sqrt{93}-9)/4$.

\begin{theorem}
There is a positive threshold $k_c^2$ such that strict amplification above the initial amplitude occurs if and only if $0<k^2<k_c^2$.
\begin{enumerate}
\item If $z_0\le z_*$ then $k_c^2=g(\tau_0)$. At equality the amplitude is strictly below the initial value for every later time. For $k^2<k_c^2$ the unique global maximum occurs at the descending crossing $g=k^2$.
\item If $z_0>z_*$ then a unique $\tau_m>\tau_0$ after the maximum of $g$ solves $Wg=I$. The threshold is $k_c^2=R(\tau_m)=g(\tau_m)>0$. At equality the mode returns exactly to its initial amplitude at $\tau_m$ and is strictly below it at all other later times. Initial decay can coexist with later strict amplification.
\end{enumerate}
For every fixed nonzero $k$, the mode ultimately decays to zero.
\end{theorem}
\begin{proof}
Direct differentiation gives
\[
 g=\frac{(1-4z)(1+2z/3)}{3\tau^2z},\qquad
 g'=\frac{4(2z+3)(4z^2+18z-3)}{81\tau^3z}.
\]
Here $z$ decreases strictly to zero, and the positive zero of the polynomial in the numerator is $z_*<1/4$. If $z_0\le z_*$, $g$ decreases strictly for $\tau>\tau_0$ to zero, so the positive $d$-weighted average $R$ satisfies
$g(\tau)<R(\tau)<g(\tau_0)$, with $R\to g(\tau_0)$ at the left endpoint. This proves the first assertion. The derivative of the amplitude exponent is $d(g-k^2)$, so its unique maximum for $0<k^2<g(\tau_0)$ is the stated crossing.

If $z_0>z_*$, $g$ increases strictly then decreases strictly. Put $J=Wg-I$. Then $J'=Wg'$ and $R'=dJ/W^2$. Since $J(\tau_0)=0$, $J$ is positive until after the unique maximum of $g$, and then decreases strictly. As $\tau\to\infty$,
\[
 g\sim\frac{C}{3H}\tau^{-4/3},\quad Wg\to\tfrac14,\quad
 I=\tfrac13\log\tau+O(1),\quad R\to0 .
\]
Thus $J\to-\infty$; there is exactly one subsequent zero. The weighted average $R$ attains its unique global maximum there; the maximum is positive since $I$ is eventually positive. The strict amplification and equality claims follow immediately from $W>0$ and the exact exponent. Finally $I-k^2W\to-\infty$ for every nonzero $k$.
\end{proof}

\section{Exact certificates of initial and delayed growth}
Use normalized $\tau_0=T_0=1$. For $H=1/10$, $k=1$, $z_0=1/10$ and
$q_0=1/5$, $d_0=3/32$. Thus $(\log |v|)'(1)=17/160>0$ despite strictly positive viscosity.

For a delayed example choose $H=1/3$, $k=1/10$. Then $q_0=-1/9$, so the initial amplitude decreases. At $\tau=8$ the explicit formula gives $T=7/12$ and $\tau A(\tau)/(\tau_0 A(\tau_0))=343/432$. Therefore
\[
 I(8)=\log(432/343)\ge89/432 .
\]
On $[1,8]$, $T\ge\tau^{-1/3}\ge1/2$, hence $d\le H/T\le2/3$ and $k^2W\le7/150<89/432$. This is an exact strict certificate of later amplification, without numerical ODE integration. In the distinct example $H=1/2$, $k=1/20$, one obtains the exact ratio $125/128$, $W(8)=135/32$, and
$k^2W(8)=135/12800<3/128\le I(8)$; initial damping also holds.

\section{Scope}
The criterion concerns the actual neutral transverse Fourier sector of the prescribed first-order conformal viscous equations. It keeps the mixed Landau-frame inertia and the true time-dependent background. Known qualitative long-wavelength vorticity growth is not a novelty claim. The contribution is the exact threshold, its unique-maximizer/equality classification, and exact delayed-growth certificates. The large $z_0$ examples need not lie in a controlled hydrodynamic gradient regime; they establish mathematical statements about the stipulated differential equations. There is no claim about Gubser flow, other vorticity components, nonlinear turbulence, causal second-order hydrodynamics, chiral currents, or experimental feasibility.
\paragraph{AI assistance and reproducibility.} ChatGPT extensively assisted mathematical research, analysis, checking and manuscript preparation under the author's direction. The proofs are analytical; standalone checks supplement rather than replace them.

\end{document}